\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,
  citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cA}{\mathcal A}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\DeclareMathOperator{\ord}{ord}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Short character sums for arbitrary moduli},
 pdfauthor={Huixi Li},pdfkeywords={Short character sums, Burgess bound, finite-field incidence geometry}}

\title{Short character sums for arbitrary moduli}
\author{Huixi Li\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China.\\
E-mail\quad lihuixi@nankai.edu.cn.
}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let \(\chi\) be a nonprincipal Dirichlet character modulo \(q\) of
conductor \(f\). We prove that
\(\sum_{M<n\le M+N}\chi(n)\ll Nq^{-c\eps^2}\)
uniformly in \(M\) for \(N\ge f^{1/4}q^\eps\) and \(0<\eps\le1\),
with absolute constants. We combine differencing in the Burgess
average with a restricted moment estimate in which we use
tangencies of rational graphs over a finite field to control
the contribution of multiple critical points modulo a prime cube.
\end{abstract}

\section{Introduction}

How short can an interval be if we require cancellation in a character
sum for every starting point? For a nonprincipal Dirichlet character
\(\chi\) modulo \(q\), put
\begin{equation*}
 I(M,N)=(M,M+N]\cap\Z,\qquad
 S_\chi(M,N)=\sum_{n\in I(M,N)}\chi(n),
\end{equation*}
where \(M\in\Z\) and \(N\) is a positive integer. In 1957
Burgess~\cite[Theorem~1]{B57} proved that \(S_\chi(M,N)=o(N)\)
uniformly in \(M\) for the Legendre symbol modulo \(p\) when
\(N>p^{1/4+\eps}\) and \(\eps>0\) is fixed.
His argument used complete moments of short sums, following
Davenport and Erd\H{o}s~\cite{DE}.

Burgess~\cite{B62first,B62,B63,B86a,B86b} extended his method to
general characters. For a primitive character \(\chi\) modulo \(q\),
the classical Burgess bound states that
\begin{equation}\label{eq:burgess}
 |S_\chi(M,N)|\ll_{r,\eta} N^{1-1/r}q^{(r+1)/(4r^2)+\eta}
\end{equation}
for every \(\eta>0\) and every integer \(r\ge2\) if \(q\) is
cubefree, and for \(r=2,3\) without this restriction.
See Iwaniec and Kowalski~\cite[Theorem~12.6]{IK}.
The same estimate holds with \(q^{(r+1)/(4r^2)+\eta}\) replaced by \(f^{(r+1)/(4r^2)}q^\eta\), for a nonprincipal character of conductor \(f\mid q\).
In fact, inclusion and exclusion over the primes
dividing \(q\) but not \(f\) gives \(O_\eta(q^{\eta/2})\) sums of
the inducing character, each of length at most \(N\), to which we
apply the primitive estimate with \(\eta/2\).

For fixed \(r\), the length exponent in \eqref{eq:burgess} is
\(1/4+1/(4r)\). This gives cancellation for \(N\ge q^{1/4+\eps}\)
when \(q\) is cubefree, but only for \(N\ge q^{1/3+\eps}\) in
general. Kerr~\cite[Theorem~4]{Kerr} estimated moments of sums of
reciprocals and obtained \eqref{eq:burgess} for primitive characters
and all fixed integers \(r\ge2\) with the additional factor
\begin{equation*}
 \left(\prod_{\substack{p^a\parallel q\\a\ge3}}p^a\right)^{(r-1)/(4r^2)-1/(32r^3)},
\end{equation*}
where \(p\) runs over primes. For \(q=p^3\) the resulting length
exponent is \(1/2-1/(32r^2)\), which exceeds \(1/3\).

We prove that \(N\ge q^{1/4+\eps}\) suffices for every modulus.
For induced characters we can replace \(q^{1/4}\) by \(f^{1/4}\).

\begin{theorem}\label{main}
There is an absolute constant \(c>0\) such that for every nonprincipal
Dirichlet character \(\chi\) modulo \(q\) of conductor \(f\),
every \(0<\eps\le1\) and every \(N\ge f^{1/4}q^\eps\), we have
\begin{equation*}
 |S_\chi(M,N)|\ll Nq^{-c\eps^2}
\end{equation*}
uniformly in \(M\), with an absolute implied constant.
\end{theorem}

The constant \(c\) can be computed explicitly.
In particular, \(S_\chi(M,N)=o(N)\) uniformly in \(M\) when
\(\log(N/f^{1/4})/\sqrt{\log q}\to\infty\).
In the usual notation for the Burgess bound we obtain the following
consequence.

\begin{corollary}
For some absolute \(C>0\) and every real \(r\ge1\), we have
\begin{equation*}
 |S_\chi(M,N)|\ll N^{1-1/r} f^{1/(4r)}q^{C/r^2}
\end{equation*}
with an absolute implied constant.
\end{corollary}

\begin{proof}
Complete periods contribute zero. Since the right side is
nondecreasing in \(N\), it suffices to consider \(1\le N\le q\).
For \(y=\log_q(N/f^{1/4})\le0\) use the trivial bound.
For \(y>0\) apply Theorem~\ref{main} with \(\eps=y\) and use
\(y/r-cy^2\le 1/(4cr^2)\).
\end{proof}

The generalized Riemann hypothesis for Dirichlet \(L\)-functions
(GRH) now has a formal proof by Alp\"oge~\cite{Alpoge} with Claude.
See also OpenAI~\cite{OAI} for the corresponding result for
Dedekind zeta functions.
For initial intervals, Granville and Soundararajan~\cite[Corollary~A]{GS1}
deduced from GRH that \(S_\chi(0,N)=o(N)\) whenever
\(\log N/\log\log q\to\infty\). If \(M\) is much larger than \(N\),
taking differences of two such estimates need not give cancellation. 
For arbitrary intervals and primitive characters, Montgomery and
Vaughan~\cite{MV} obtained from GRH the bound
\(\max_M |S_\chi(M,N)|\ll\sqrt q\log\log q\) for large \(q\);
see Granville and Soundararajan~\cite[Theorem 6]{GS2} for a simpler proof.
Take, for example, \(q=p^3\) and \(N=\lceil p^{4/5}\rceil\).
Neither this last estimate nor \eqref{eq:burgess} with \(r=3\)
gives cancellation, whereas Theorem~\ref{main} with \(\eps=1/60\)
gives
\begin{equation*}
 \max_M |S_\chi(M,N)|\ll Np^{-c/1200}.
\end{equation*}
Our proof does not use GRH.

We describe the difficulty at a prime cube by comparing our argument
with the proof for prime moduli in Iwaniec and
Kowalski~\cite[Section~12.4, Lemmas~12.7 and~12.8]{IK}. In the Burgess average one
translates \(n\) by \(uv\), where \(1\le u\le U\), \(1\le v\le V\)
and \(UV\le N\). If \((u,q)=1\), multiplicativity gives a short
sum in \(v\) starting at \(X\equiv n/u\pmod q\).
H\"older's inequality separates the second moment of the
multiplicities of these fractions from a high moment of the short
sums. For \(q=p\) the latter is bounded by
\begin{equation*}
 \sum_{X\bmod p}|S_\chi(X,V)|^{2r}
 \ll_r pV^r+\sqrt p\,V^{2r}.
\end{equation*}
In the expansion, a shift occurring just once modulo \(p\) suffices
for the Weil bound. When \(V\le p\), the remaining tuples have
at most \(r\) distinct entries and contribute \(O_r(pV^r)\) in all.

For \(q=p^3\), distinct shifts do not suffice for square-root
cancellation in a complete sum. Let
\begin{equation*}
 g(X)=(X-1)(X+2)(X+3)(X+6).
\end{equation*}
For every primitive \(\chi\bmod p^3\) and all sufficiently large
primes \(p\),
\begin{equation*}
 \sum_{X\bmod p^3}\chi(g(X))\overline{\chi(g(-X))}
 =p^2+O(p^{3/2}).
\end{equation*}
Since \(g(X)-g(-X)=20X^3\), the terms with \(p\mid X\)
contribute \(p^2\). All other admissible critical points are simple, since the numerator of the logarithmic derivative is
\(20X^2(-X^4+25X^2-108)\). Section~\ref{completion} then gives
the error term. Translating \(X\) by \(7\) places all eight
shifts in \([1,13]\).

We therefore need to control the frequency of multiple critical points. 
Burgess~\cite[Theorems~1 and~2]{B97} estimated fourth and sixth
moments averaged over nonprincipal characters modulo \(p^3\)
of order dividing \(p^2\). For each primitive \(\chi\bmod p^3\),
\(p\ge5\) and \(V\le p\), Meng~\cite[Theorem~2]{Meng} proved that
\begin{equation*}
 \sum_{X\bmod p^3}|S_\chi(X,V)|^8
 \ll p^{3/2}V^8+p^2V^7+p^3V^4.
\end{equation*}
After division by \(V^8\) the middle term is \(p^2/V\).
Since \(NU\le N^2/V\), the ratio of this term to \(NU\) is at
least \(p^2/N^2\). Thus this estimate alone gives no saving
in the Burgess average for \(N\le p\).

Iwaniec and Kowalski~\cite[p.~328]{IK} observe that the moment
can be restricted to the classes represented by the fractions.
We choose the classes to omit according to how often a multiple
critical point can occur, independently of the fractions.
Let \(p\) be an odd prime. For any fixed integer \(j\ge1\)
and \(V\ge p^{1/j}\), Proposition~\ref{moment} gives a set \(E\) of
\(O_j(\sqrt p\log^2(2p))\) classes modulo \(p\) such that
for every primitive \(\chi\bmod p^3\) we have
\begin{equation*}
 \sum_{\substack{X\bmod p^3\\ X\bmod p\notin E}}
 \left|\frac{S_\chi(X,V)}{V}\right|^{6j}\ll_j p^{3/2}.
\end{equation*}
For each \(u\) coprime to \(p\), the omitted fractions correspond
to \(n\bmod p\in uE\). There are at most \(|E|(N/p+1)\) such
integers in the original interval. On the remaining classes we
use the second moment of the multiplicities modulo \(p^3\).
If \(N\ge p^{3/4+\eps}\), we can choose \(U,V\) so that both
\(NU/p^{3/2}\) and \(N/(UV)\) exceed a fixed positive power
of \(p\), with \(V\ge p^{1/j}\) for \(j\) sufficiently large
in terms of \(\eps\). This gives a power saving.

To choose the exceptional classes we use incidence geometry over
\(\F_p\). On expanding the moment, write \(F\) for the logarithmic
derivative of the resulting quotient of products of linear factors.
Only classes \(x\bmod p\) at which all these factors are nonzero
can contribute. On such a class the sum has absolute value
\(p^{3/2}\) if \(x\) is a simple zero of \(F\), but can have
absolute value \(p^2\) at a multiple zero.
We divide the shifts into three independent groups with the same
distribution. For one group write \(G\) for
its logarithmic derivative and \(\rho_x(\vec{z})\) for the probability
that \((G(x),G'(x))=\vec{z}\in\F_p^2\) with all factors nonzero at \(x\).

Equality of these pairs for two distinct rational functions means
that their graphs are tangent. We turn the tangency bound of
Ellenberg, Solymosi and Zahl~\cite{ESZ} into a bound for the sum over
\(x\) of
\begin{equation*}
 A(x)=\sum_{\vec{z}\in\F_p^2}\rho_x(\vec{z})^{3/2}
\end{equation*}
by sampling the functions according to the sizes of the masses.
This explains the choice of three groups. The exponent \(3/2\)
in the incidence bound is precisely the exponent in Young's
inequality for the convolution of three functions evaluated at one
point. The probability of \(F(x)=F'(x)=0\) with all factors nonzero
is at most \(A(x)^2\). Omitting the largest values of \(A(x)\)
reduces the sum of these squares to at most \(p^{-1/2}\), which
compensates for the extra factor \(\sqrt p\) at a multiple root.

A second difficulty is that a general modulus may contain many
prime cubes or higher powers. We use the \(q\)-analogue of van der
Corput differencing introduced by Heath-Brown~\cite{HB78} and applied
to short character sums by Graham and Ringrose~\cite{GR}.
For small prime factors we can apply differencing in the original interval.
In the remaining case we write \(q=PQ\) and apply differencing in \(v\)
inside the Burgess average, before taking moments. We prescribe
steps whose product is divisible by \(P\). A prime power can then
be removed even when none of the individual steps is divisible by it.
Completing modulo \(Q\) instead of \(q\) reduces the required size
of \(NU\) by a factor \(P^{1/2}\). This allows us to take \(V\)
large enough to accommodate the steps. We choose \(P\) so that
\(Q\) is free of fourth powers and contains at most one prime cube.
The number of steps stays bounded and the moment order is
\(O(1/\eps)\), giving the quadratic dependence on \(\eps\)
in Theorem~\ref{main}.

In Section~\ref{differences} we treat the moduli for which we can
apply differencing in the original interval. In Section~\ref{graphs} we
prove the estimate for rational graphs and in Section~\ref{moments}
we apply it to the restricted moment. Section~\ref{burgess} gives
the Burgess average with prescribed steps. In Section~\ref{finish}
we choose the factors and pass to induced characters.

\section{Differencing and completion}\label{differences}

Throughout the proof \(q\) denotes the modulus, \(\omega(q)\) the
number of its distinct prime factors and \(\tau(q)\) the number of
its positive divisors. We use \(C^{\omega(q)}\tau(q)^C=q^{o(1)}\)
for fixed \(C\). We write \(\one\) for an indicator, \(\PP\) for
probability and \(\E\) for expectation, with uniform measure on
the indicated finite sets unless specified otherwise. Put \(\e_m(x)=\exp(2\pi i x/m)\), with rational
arguments interpreted modulo \(m\) when the denominator is a unit.
We use the following elementary identity for a primitive character
\(\psi\) modulo \(p^e\). If \(1\le a\le e/2\), then
\begin{equation}\label{digits}
 \psi(1+p^{e-a}z)=\e_{p^a}(Az),\qquad p\nmid A.
\end{equation}
Multiplication on the left corresponds to addition modulo
\(p^a\), and primitivity excludes a trivial restriction to
\(1+p^{e-1}\Z\).

Let \([t]=\{1,\ldots,t\}\). For a vector \(\vec{u}=(u_1,\ldots,u_t)\)
and \(S\subseteq[t]\) put \(u_S=\sum_{i\in S}u_i\). Define
\begin{equation*}
 \Delta_{\vec{u}} g(n)=
 \prod_{\substack{S\subseteq[t]\\ |S|\,\mathrm{even}}}g(n+u_S)
 \prod_{\substack{S\subseteq[t]\\ |S|\,\mathrm{odd}}}\overline{g(n+u_S)}.
\end{equation*}
To see which prime powers disappear after differencing, put
\begin{equation*}
 D_t(X)=\prod_{S\subseteq[t]}(X+u_S)^{(-1)^{|S|}}
 \qquad (t\ge1).
\end{equation*}
On units we have \(\Delta_{\vec{u}}\chi(n)=\chi(D_t(n))\).

\begin{lemma}\label{lem:common}
Suppose that \(p\nmid n+u_S\) for all \(S\subseteq[t]\).
If \(p^e\mid u_1\cdots u_t\), then \(D_t(n)\equiv1\pmod{p^e}\).
If \(1\le a\le e/2\), \(p^a\mid u_i\) for every \(i\) and
\(p^{e-a}\mid u_1\cdots u_t\), then
\begin{equation}\label{eq:common}
 D_t(n)\equiv 1-(t-1)!\,u_1\cdots u_t\,n^{-t}\pmod{p^e}.
\end{equation}
\end{lemma}

\begin{proof}
On clearing denominators in \(D_t(X)-1\), the numerator vanishes
when any \(u_i=0\). Hence it is divisible by \(u_1\cdots u_t\),
which proves the first assertion.

For the second, expand \(D_t(X)-1\) in the \(u_i\) at the origin.
The coefficients belong to \(\Z[X,X^{-1}]\) and every monomial
contains \(u_1\cdots u_t\). The coefficient of this product is
therefore the same as in the formal series over \(\mathbb Q(X)\)
\begin{equation*}
 \log D_t(X)=\sum_{S\subseteq[t]}(-1)^{|S|}\log(1+u_S/X).
\end{equation*}
Only \(S=[t]\) contributes, giving \(-(t-1)!X^{-t}\).
At \(X=n\) the original expansion is valid modulo \(p^e\) since
\(n\) is a unit and the \(u_i\) are nilpotent modulo \(p^e\).
Every term of higher degree has an extra factor divisible by \(p^a\)
and hence vanishes. This proves \eqref{eq:common} even for \(p\le t\).
\end{proof}

For the complete sums we use the following forms of the bounds
of Weil~\cite{Weil}. Let
\(f\in\F_p(X)\) have numerator and denominator of degree at most
\(D\). For a nontrivial multiplicative character \(\psi\) of order
\(k\), the sum of \(\psi(f(x))\) over regular nonzero values is
\(O_D(\sqrt p)\) if \(f\) has a zero or pole of order prime to \(k\).
The sum of \(\e_p(f(x))\) over regular arguments is \(O_D(\sqrt p)\)
if \(f\) has a pole of order prime to \(p\). These estimates follow for extension degree one from Fu and Wan~\cite[Theorems~4.5 and~4.6]{FW},
using the corrected Theorem~4.6. The constants in both estimates
are \(O(D+1)\), since the sums of degrees of distinct factors and
of poles in those theorems are \(O(D+1)\). The first condition rules out a \(k\)-th
power over \(\overline{\F}_p\). The second rules out \(g^p-g\), whose
poles have orders divisible by \(p\). In the additive case take the
multiplicative factor to be \(1\). Omitting \(O(D+1)\) additional
arguments does not affect either bound. We also use the first sum
with a factor \(\e_p(ax)\). For \(a\ne0\), Theorem~4.6 of the
same reference applies because \(aX\) has a simple pole at infinity.

We first treat moduli for which we can apply differencing
directly to the original interval.
For a primitive character, Chang~\cite{Chang} obtained cancellation
even for certain lengths \(q^{o(1)}\) when the largest prime factor
is small. Banks and Shparlinski~\cite{BS} treated powerful moduli
with sufficiently large and comparable prime exponents.
Cochrane, Granville and Zheng~\cite[Theorem~1]{CGZ} proved bounds
for mixed sums of rational functions. Their hypotheses include
\(N\ge y^{1+\eps}\) with \(y\) a fixed positive power of \(q\).
All full prime powers in \(q\) must be at most \(y\), apart from
a possible prime in \((y,y^2]\). We allow the same prime in several
differencing steps. For example, this lets us treat
\(q=p^4\) already for \(N\ge p^{1+4\eps}\).

\begin{proposition}\label{small}
Let \(\chi\) be primitive modulo \(q>1\), and suppose that
\begin{equation*}
 \prod_{\substack{p^e\parallel q\\p>q^{1/4}}}p^e\le q^{9/20}.
\end{equation*}
If \(0<\eps\le1/100\) and \(N\ge q^{1/4+\eps}\), then
\(|S_\chi(M,N)|\ll Nq^{-c_1\eps}\) for an absolute \(c_1>0\).
\end{proposition}

\begin{proof}
We may suppose that \(q\) is sufficiently large. We leave a
divisor \(R\) for completion and write \(q/R=m_1\cdots m_t\),
where \(1\le t\le10\).
The factors need not be coprime. For \(m_iH\le N\) and
\(u_i=m_i h_i\) we have
\begin{equation}\label{vd}
 \left|\frac{S_\chi(M,N)}N\right|^{2^t}
 \ll H^{-1}+\E_{\vec{h}}\frac1N
 \left|\sum_{n\in J_{\vec{u}}}\Delta_{\vec{u}}\chi(n)\right|,
\end{equation}
where \(\vec{h}=(h_1,\ldots,h_t)\) is uniform on \(\{1,\ldots,H\}^t\),
and \(J_{\vec{u}}=\bigcap_{S\subseteq[t]}(I(M,N)-u_S)\).
For \(b\) bounded by one and supported on any interval of length at
most \(N\), Cauchy's inequality on the union of the \(H\) translates
gives
\begin{equation*}
 \left|\frac1N\sum_n b(n)\right|^2
 \le \frac{2}{NH^2}\sum_n\left|\sum_{j=1}^H b(n+jm_i)\right|^2
 \le\frac2H+\frac4{NH}\sum_{h=1}^H
       \left|\sum_n b(n)\overline{b(n+m_ih)}\right|.
\end{equation*}
Iterating and using Cauchy's inequality on each average proves
\eqref{vd}.

By Lemma~\ref{lem:common}, each \(p^e\parallel q\) with \(p\nmid R\)
merely excludes the residues \(-u_S\bmod p\).
After identifying coincident residues at each prime, we expand
the unit conditions. This gives at most
\((1+2^t)^{\omega(q)}=q^{o(1)}\) progressions of steps coprime
to \(R\). The remaining product, denoted by \(G(n)\), will have
period \(R\). On each progression complete periods and a remainder
give a bound, after division by \(N\), of
\begin{equation}\label{period}
 \left|\E_{n\bmod R}G(n)\right|+R/N .
\end{equation}

We describe first the factor of \(G\) at a prime \(p>10\) occurring
once in \(R\). Write \(p^e\parallel q\) and \(J=\{i:p\mid m_i\}\).
Exclude the choices for which some \(p\mid h_i\) or two subset sums
of \((u_i)_{i\notin J}\) coincide modulo \(p\). Their proportion
is \(O(1/p+1/H)\), by fixing all but one variable. For uniform
steps \(h_i\bmod p\) it is \(O(1/p)\).
When \(e=1\), we have a nonprincipal character of a product of
distinct linear factors with exponents \(1,-1\).
When \(e>1\), apply \eqref{eq:common} to the \(j=|J|\) steps in
\(J\). Their product has valuation \(e-1\). By \eqref{digits}
these differences give \(\one_{p\nmid n}\e_p(A n^{-j})\) with
\(p\nmid A\), since \(p>j\). The remaining differences give distinct
translates of this pole with alternating signs. Thus in either
case the complete sum with any linear additive twist is \(O(\sqrt p)\).
The twist does not affect the finite poles. For the excluded choices
the factor still has period \(p\) and depends only on \(\vec{h}\bmod p\).
In fact the same calculation for \(e>1\) allows \(A=0\bmod p\)
and repeated translates, with the unit conditions retained.

Put \(\zeta=1/1000\). If the largest prime factor \(p\) of \(q\)
is at least \(q^\zeta\), take \(R=p\). Two prime factors greater
than \(q^{1/4}\), counted with multiplicity, would have product
greater than \(q^{9/20}\). Thus every prime factor of \(q/p\)
is at most \(q^{1/4}\). Group these factors with
multiplicity, starting a new group just before the product would
exceed \(q^{1/4}\). Two consecutive groups have product greater
than \(q^{1/4}\), so there are at most ten groups. Take \(H=\lfloor q^{\eps/2}\rfloor\).
For the excluded choices we bound the inner sum in \eqref{vd}
by \(N\) before expanding the unit conditions. For the others, Fourier inversion on
each progression gives, in place of \eqref{period},
\begin{equation*}
 \ll p^{-1/2}+\sqrt p\log(2p)/N .
\end{equation*}
Here the sum of the absolute values of the nonzero geometric sums
is \(O(p\log(2p))\). Since \(q^\zeta\le p\le q^{9/20}\), the
factor \(q^{o(1)}\) is absorbed by a fixed power saving.

Suppose henceforth that all prime factors are smaller than \(q^\zeta\).
Take \(H=\lfloor q^{1/32}\rfloor\). We choose \(q^\zeta\le R\le
q^{2\zeta}\) and \(m_i\le q^{1/5}\). Since \(H\ge R\) for large
\(q\), the average of any nonnegative function of
\(\vec{h}\bmod R\) over \(\{1,\ldots,H\}^t\) is at most
\(2^t\) times its uniform average modulo \(R\).

If the product of the \(p^e\parallel q\) with \(e\le10\) is at
least \(q^{1/2}\), the product of the corresponding primes \(p>10\)
is \(\gg q^{1/20}\). Multiply such primes until the product \(R\)
first reaches \(q^\zeta\). Group the factors of \(q/R\) as above
with upper bound \(q^{1/5}\), giving \(t\le10\). At each \(p\mid R\)
the preceding description shows that the factor depends on
\(\vec{h}\bmod p\) only. Its mean in \(n\) has expected absolute value
\(O(p^{-1/2})\), including the excluded choices. By the Chinese
remainder theorem the expected first term of \eqref{period} is
\(\ll R^{-1/2+o(1)}\).

Otherwise the product of the \(p^e\parallel q\) with \(e\ge11\)
exceeds \(q^{1/2}\). Since \(\lfloor e/11\rfloor\ge e/22\) for
these exponents, we can choose \(R\) in the same range with
\(R^{11}\mid q\). Start ten groups with \(R\) in each, and assign
each prime factor of \(q/R^{11}\) to a smallest group. The largest
and smallest group sizes differ by a factor at most \(q^\zeta\).
Thus \(t=10\) and \(m_i\le q^{1/10+\zeta}\).

For \(p^a\parallel R\), \(p^e\parallel q\), every step is divisible
by \(p^a\) and \(\prod_i m_i\) has valuation \(e-a\).
Equations \eqref{eq:common} and \eqref{digits} therefore give
\begin{equation*}
 G(n)=\one_{(n,R)=1}\e_R\big(A\,9!\,h_1\cdots h_{10} n^{-10}\big)
\end{equation*}
for a unit \(A\bmod R\) independent of \(\vec{h}\). The phase is
evaluated only on units.
For uniform \(\vec{h}\bmod R\) expand the square of the first term in
\eqref{period} and sum over \(h_1\). The two units \(n,n'\) must
satisfy \(n^{10}\equiv(n')^{10}\pmod{R/d}\), where
\(d=(R,9!h_2\cdots h_{10})\). For each \(n\) there are at most
\(20^{\omega(R)}d\) choices of \(n'\), by the structure of the
unit groups at prime powers, including powers of two.
Since \(d\le9!\prod_{i=2}^{10}(R,h_i)\) and
\(\E(R,h_i)=\sum_{a\mid R}\varphi(a)/a\le\tau(R)\),
independence gives \(\E d\le9!\,\tau(R)^9\).
The mean square is therefore \(O(R^{-1+o(1)})\).
In both cases \eqref{period} now saves a fixed power of \(q\)
even after summing over the progressions. Taking roots in
\eqref{vd} proves the proposition.
\end{proof}

\section{Tangencies of rational graphs}\label{graphs}

We give the argument of Ellenberg, Solymosi and
Zahl~\cite[Theorem~1]{ESZ} for the special case of rational graphs
to keep track of the degree as the moment order increases. Here the
degree of a rational function is the larger of the degrees of its
reduced numerator and denominator. A triple \((x,y,z)\) belongs to
the graph of \(f\) if \(f\) is regular at \(x\), \(f(x)=y\) and
\(f'(x)=z\).

\begin{lemma}\label{lem:graphs}
For every positive integer \(D\) there are constants \(c_D,K_D>0\)
with the following property. Let \(f_1,\ldots,f_n\) be distinct
elements of \(\F_p(X)\), with reduced numerators and denominators
of degree at most \(D\). Suppose \(n\le c_D p^2\). There are at most
\(K_D n^{3/2}\) triples \((x,y,z)\in\F_p^3\) for which at least two
of the functions are regular at \(x\) and satisfy
\(f_i(x)=y,\ f_i'(x)=z\).
\end{lemma}

\begin{proof}
For bounded \(n\) the assertion follows by counting at most \(2D\)
intersections for each pair. Choose \(A_D\) sufficiently large that
\(T=\lceil A_D\sqrt n\rceil\) satisfies
\begin{equation*}
 \binom{T+3}{3}>n((2D+1)T+1).
\end{equation*}
We can assume \(T<n\) by treating a bounded range separately.
On decreasing \(c_D\) we have \(T<p\) and \(2D<p\).

There exists a nonzero \(P\in\F_p[X,Y,Z]\) of total degree at most
\(T\) with \(P(X,f_i,f'_i)=0\) identically for every \(i\).
In fact, for \(f_i=A/B\), multiplication by \(B^{2T}\) after
substitution gives a polynomial in \(X\) of degree at most
\((2D+1)T\), since \(f_i'=(A'B-AB')/B^2\). Equating coefficients
gives fewer homogeneous linear conditions than unknowns.
Choose such a \(P\) of least total degree.

Suppose \(f,g\) share a triple at \(x\). Write
\(a=\ord_x(f-g)\). Then \(2\le a\le2D<p\), so
\(\ord_x(f'-g')=a-1\). Subtract the two identities for \(P\).
In the expansion at \((X,g,g')\) every term involving \(f-g\)
vanishes to order at least \(a\), as do terms involving two or
more factors of \(f'-g'\). It follows that
\begin{equation*}
 (f'-g')P_Z(X,g,g')\equiv0\pmod{(X-x)^a}
\end{equation*}
in the ring of rational functions regular at \(x\). Thus
\(P_Z(x,y,z)=0\) at every shared triple.

If every graph contained more than \((2D+1)T\) shared triples, then
\(P_Z(X,f_i,f_i')\) would vanish identically for each \(i\) by the
same degree bound. Here triples on one graph have distinct first
coordinates. Minimality would give \(P_Z=0\) as a polynomial.
Since \(T<p\), this makes \(P\) independent of \(Z\). But a nonzero
polynomial in \(Y\) over \(\F_p(X)\) of degree at most \(T<n\)
cannot have all \(f_i\) as roots.
We can therefore delete one graph with \(O_D(\sqrt n)\) shared
triples. Every triple lost in the deletion was on that graph.
Repeating with the smaller family and summing
\(\sum_{j\le n}\sqrt j\) proves the lemma.
\end{proof}

For later use, we can take \(K_D+c_D^{-1}\ll(D+1)^{O(1)}\).
For example \(A_D=10\sqrt{D+1}\) works in the dimension count.
When \(T\ge n\) we have \(n\ll D+1\) and may count pairs.
Taking \(c_D=1/(10^4(D+1)^2)\) ensures \(2D,T<p\) otherwise.
At each deletion we lose \(O((D+1)^{3/2}\sqrt n)\) triples.

A pair of functions determines only a bounded number of common
triples unless the functions coincide. Many different functions,
however, may give the same triple. We choose a random subfamily
in which a given triple has a good chance of occurring exactly twice.

\begin{lemma}\label{sampling}
Let \(F\) be a random rational function in \(\F_p(X)\) of degree
at most \(D\ge1\). For each \(x\in\F_p\), let \(B_x\) be an event
on which \(F\) is regular at \(x\), and put
\begin{equation*}
 \rho_x(\vec{z})=\PP\big(B_x,\ (F(x),F'(x))=\vec{z}\big),
 \quad \vec{z}\in\F_p^2,\qquad A(x)=\sum_{\vec{z}}\rho_x(\vec{z})^{3/2}.
\end{equation*}
If \(\widetilde F\) is an independent copy of \(F\), then
\begin{equation*}
 \sum_{x\in\F_p} A(x)
 \ll (D+1)^{O(1)}\log(2p)+p\,\PP(F=\widetilde F)^{1/2},
\end{equation*}
where equality means identity of rational functions.
\end{lemma}

\begin{proof}
Enlarging \(B_x\) to the event that \(F\) is regular at \(x\)
can only increase the left side. We consider only positive masses.
Write \(\pi_f=\PP(F=f)\). If one function \(f\) accounts for at
least half of \(\rho_x(\vec{z})\), assign this mass to \(f\).
For fixed \(x\), at most one mass is assigned to each \(f\).
Their total contribution is at most
\begin{equation*}
 2^{3/2}p\sum_f\pi_f^{3/2}
 \le 2^{3/2}p\left(\sum_f\pi_f^2\right)^{1/2}.
\end{equation*}
The masses at most \(2/(c_Dp^2)\) contribute \(O(c_D^{-1/2})\)
since their sum is at most \(p\). Here \(c_D\) is as in
Lemma~\ref{lem:graphs}.

Group the remaining masses in ranges \(M<\rho_x(\vec{z})\le 2M\)
with \(M\) a negative power of two. Draw
\(k=\max(2,\lfloor 1/(2M)\rfloor)\) independent samples.
Then \(k\le c_Dp^2\) whenever this range occurs. For a mass \(a\)
in this range the probability of exactly two hits coming from
distinct functions is at least
\begin{equation*}
 \tfrac12\binom k2 a^2(1-a)^{k-2}\gg 1.
\end{equation*}
Conditional on a hit, each function has probability at most
\(1/2\). Also \(a>1/4\) if \(k=2\) and \(1/2<ka\le1\) otherwise.
After repeated functions are removed, every such triple is still
shared. Taking expectations in Lemma~\ref{lem:graphs} bounds their
number in the range by \(O(K_D M^{-3/2})\). Summing over the
\(O(\log(2p))\) ranges proves the assertion.
\end{proof}

For the application we use counting measure on \(\F_p^2\).
Young's convolution inequality gives
\begin{equation}\label{young}
 \|\rho_x*\rho_x*\rho_x\|_\infty
 \le \|\rho_x\|_{3/2}^3=A(x)^2 .
\end{equation}
Consequently if \(L\ge1\) and \(\sum_x A(x)\le L\), the set
\(E=\{x:A(x)>1/(L\sqrt p)\}\) satisfies
\begin{equation}\label{trunc}
 |E|\le L^2\sqrt p,\qquad
 \sum_{x\notin E}\|\rho_x*\rho_x*\rho_x\|_\infty\le p^{-1/2}.
\end{equation}

\section{The restricted moment}\label{moments}

Let \(Q>1\) be free of fourth powers, with at most one prime cube
dividing it, and assume that any such cube is odd. Let \(\psi\)
be primitive modulo \(Q\). We allow the shifts in the moment
to be multiples of prescribed integers. This lets us
remove the other factors of the original modulus before completion.

Throughout this section \(V,t,m,j\) are positive integers.
For \(1\le t\le 10\) fix integers \(1\le l_i\le V\) coprime to
\(Q\), and put \(K_i=\lceil V/l_i\rceil\), \(K=\min_i K_i\).
Write \(\vec{k}=(k_1,\ldots,k_t)\). For
\(g_X(v)=\psi(X+v)\one_{[1,V]}(v)\) set
\begin{equation}\label{T}
 T(X)=\frac{1}{V\prod_i K_i}
 \sum_{v\in\Z,\,\vec{k}\in\Z^t}
 \Delta_{(l_1k_1,\ldots,l_tk_t)}g_X(v).
\end{equation}
Summing over \(v,k_t\) gives a sum of squares in the classes
modulo \(l_t\), so \(T(X)\ge0\). For fixed \(v\) each neighbour
\(v+l_i k_i\) has at most \(K_i\) choices, giving \(T(X)\le1\).
For \(t=l_1=1\) this is \(|S_\psi(X,V)/V|^2\).

\subsection{The shifts and their coincidences}

To estimate \(T(X)^m\) we shall sum over a larger set of shifts
in which the variables are independent. For \(1\le a\le m\)
take \(v_a\) uniform on \([1,V]\cap\Z\) and \(k_{ai}\) uniform
on the integers \(|k_{ai}|<K_i\), all independently. Write
\begin{equation*}
 y_{a,S}=v_a+\sum_{i\in S}l_i k_{ai},\qquad
 F_m(X)=\sum_{a=1}^m\sum_{S\subseteq[t]}
                 \frac{(-1)^{|S|}}{X+y_{a,S}} .
\end{equation*}
Call a residue occurring just once among the \(m2^t\) shifts
modulo \(p\) a singleton. It gives a simple pole of \(F_m\)
over \(\F_p\). We need a bound for the probability of its absence.
For each prime \(p\mid Q\) put \(K(p)=\min(K,p)\).

\begin{lemma}\label{rank}
For every prime \(p\mid Q\) we have
\begin{align*}
 \PP(\text{no singleton modulo }p)
 &\le (Cm)^{Cm} K(p)^{-m},\\
 \PP(F_m=\widetilde F_m\text{ in }\F_p(X))
 &\le (Cm)^{Cm} K(p)^{-2m},
\end{align*}
where \(C\) is absolute and the tilde denotes an independent copy.
\end{lemma}

\begin{proof}
Work over \(\F_p\), with one block of \(t+1\) variables for each
\(a\). In every block having an internal coincidence choose one
such equality. If there are \(b\) such blocks, these give \(b\)
independent equations, since their supports are disjoint and
\(p\nmid l_i\).

In each remaining block choose an occurrence in another block
of each of \(v_a\) and \(v_a+l_1 k_{a1}\). Project the rows
of these equations onto the \(m-b\) remaining blocks, and choose
a basis from the projected rows. On each of these blocks the
row space projects onto a space of dimension at least two, since
the two indicated forms are independent. Each basis row meets at
most two blocks. Counting these incidences shows that the basis
has at least \(m-b\) rows. The original system therefore has rank
at least \(m\).

There are at most \((Cm)^{Cm}\) choices of the equations.
After fixing the free variables, each pivot variable has a
prescribed residue of probability at most \(2/K(p)\). This proves
the first bound. For the second, a singleton in the combined list
of \(2m\) blocks would give a pole of \(F_m-\widetilde F_m\).
\end{proof}

\subsection{Completion at a prime power}\label{completion}

Write \(\psi=\prod_{p^e\parallel Q}\psi_{p^e}\). Each factor is
primitive. At \(p\) we call \(x\) admissible if all \(x+y_{a,S}\)
are nonzero modulo \(p\), even when some terms cancel in \(F_m\).
The product to be summed modulo \(p^e\) is
\begin{equation*}
 \prod_{\substack{a,S\\ |S|\,\mathrm{even}}}\psi_{p^e}(X+y_{a,S})
 \prod_{\substack{a,S\\ |S|\,\mathrm{odd}}}\overline{\psi_{p^e}(X+y_{a,S})}.
\end{equation*}
We recall the calculation, since the loss at a multiple root is
important here. For more general mixed sums at prime powers see
Cochrane and Granville~\cite{CG}.

Suppose there is a singleton at \(p\). Clearing denominators shows
that \(F_m\) has at most \(m2^t-1\) admissible roots modulo \(p\).
For \(e=1\) the complete sum is \(O(m\sqrt p)\) by the multiplicative
Weil bound, since the product inside the character has a simple
zero or pole. For \(e=2\) write \(X=x+pu\).
By \eqref{digits} the sum on each admissible class is, up to
a factor of modulus one, \(\sum_{u\bmod p}\e_p(AuF_m(x))\).
Thus the complete sum is \(O(mp)\).

For \(e=3\) the prime \(p\) is odd. We use the character formula
of Postnikov~\cite{Postnikov} in the case of a prime cube, as in
Meng~\cite[Section~4]{Meng}. Here it takes the form
\(\psi_{p^3}(1+pz)=\e_{p^2}(A(z-pz^2/2))\) with \(p\nmid A\).
In fact \(1+pz\mapsto z-pz^2/2\bmod p^2\) is an isomorphism
by direct calculation, and primitivity gives the unit condition.
For an integer lift of an admissible \(x\), write \(X=x+pu\).
We evaluate \(F_m(x)\) modulo \(p^2\) using the original integer
shifts in its defining sum. Up to a constant of modulus one
the sum on this class is
\begin{equation*}
 \sum_{u\bmod p^2}\e_{p^2}
 \big(A(uF_m(x)+pu^2 F'_m(x)/2)\big).
\end{equation*}
Putting \(u=v+pw\) and summing over \(w\bmod p\) gives zero
unless \(F_m(x)\equiv0\pmod p\). If \(F_m(x)\equiv pB\pmod{p^2}\),
we are left with
\(p\sum_{v\bmod p}\e_p(A(Bv+v^2F'_m(x)/2))\).
At a simple root the quadratic Gauss sum gives absolute value
\(p^{3/2}\). At a multiple root the sum vanishes unless
\(B\equiv0\pmod p\), in which case its absolute value is \(p^2\).
Thus after division by \(p^{3/2}\) the sum over any set of classes
is bounded in modulus by
\begin{equation}\label{eq:cube}
 m2^t+\sqrt p\sum_{x}^{*}\one_{\{F_m(x)=F'_m(x)=0\}},
\end{equation}
where the star restricts \(x\) to the admissible classes of that set.

\subsection{Choosing the classes}

The following estimate will be used with \(j\) of order \(1/\eps\).
All constants implicit in it are absolute.

\begin{proposition}\label{moment}
Let \(m=3j\), \(j\ge1\), and choose an absolute \(C\) sufficiently
large. If \(p^3\mid Q\), put
\begin{equation*}
 L=(Cj)^C\log(2p)+p(Cj)^{Cj}K(p)^{-j}.
\end{equation*}
There is a set \(E\subseteq\F_p\) of size at most \(L^2\sqrt p\),
independent of \(\psi\), such that
\begin{equation}\label{bound}
 \sum_{X\bmod Q}' T(X)^m
 \le 2^{mt}\left\{ (Cm)^{\omega(Q)}\sqrt Q
       +Q(Cm)^{Cm}\sum_{\ell\mid Q,\ \ell\ {\rm prime}} K(\ell)^{-m}
       \right\}.
\end{equation}
The prime excludes \(X\bmod p\in E\). If no prime cube divides
\(Q\), the same bound holds without any exclusion.
\end{proposition}

\begin{proof}
At the prime cube apply Lemma~\ref{sampling} to \(F_j\bmod p\),
of degree at most \(j2^t\), with \(B_x\) the event of admissibility.
By Lemma~\ref{rank} the sum of \(A(x)\) is at most \(L\).
The three blocks of \(j\) copies are independent. Both values and
derivatives add, and admissibility is required in each block.
Thus the probability in the second term of \eqref{eq:cube} at a
given \(x\), including admissibility, is
\((\rho_x*\rho_x*\rho_x)(\vec{0})\). By \eqref{young} and
\eqref{trunc} the expected second term off \(E\) is at most one.

Expand \eqref{T} to the power \(m\) and sum first in \(X\).
Take absolute values of these complete sums before dropping the
conditions \(1\le y_{a,S}\le V\), which do not involve \(X\).
The ratio of the size of the independent box to the normalizing
denominator is \(\prod_i(2-1/K_i)^m\le2^{mt}\).
If a prime has no singleton, use the bound \(Q\) and
Lemma~\ref{rank}. On all other tuples the Chinese remainder theorem
factors the sum, since the restriction concerns at most one prime.
For \(\ell^e\parallel Q\) with \(e=1,2\), the corresponding
factor is bounded in modulus by \(Cm\ell^{e/2}\). At the prime cube
we use \eqref{eq:cube}. Its second term is nonnegative, so we may
average this term over all tuples. The bound just proved then
gives \eqref{bound}.
\end{proof}

In the case \(Q=p^3\) and \(t=l_1=1\) we recover the restricted
moment stated in the introduction. For \(V\ge p^{1/j}\) we have
\(K(p)\ge p^{1/j}\), so that \(L\ll_j\log(2p)\) and
\(p^3K(p)^{-3j}\le1\). The same exceptional set works for every
primitive \(\psi\bmod p^3\). For \(p\ge5\), \(j\ge2\) and
\(\sqrt p\le V\le p\), the eighth moment estimate of
Meng~\cite[Theorem~2]{Meng} already gives this with
\(E=\varnothing\), since \(|S_\psi(X,V)|\le V\).
For \(q=p^3\) we shall need the range \(V<\sqrt p\).

\section{The Burgess average}\label{burgess}

Let \(q=PQ\), \((P,Q)=1\), and write the primitive character
\(\chi=\chi_P\psi\), with \(\psi\) modulo \(Q\) as in
Section~\ref{moments}. Use \(\chi_1=1\). Suppose that
\(P=l_1\cdots l_t\), with the \(l_i\) as in \eqref{T}.
When \(P=1\) take \(t=l_1=1\).

\subsection{Prescribing the steps}

We need \(u\) to be a unit only modulo \(Q\). The following
inequality explains the choice of the steps \(l_i k_i\).

\begin{lemma}\label{remove}
For \((u,Q)=1\) and \(X\equiv n/u\pmod Q\) we have
\begin{equation*}
 \left|\frac1V\sum_{v=1}^V\chi(n+uv)\right|
 \ll T(X)^{1/2^t}.
\end{equation*}
\end{lemma}

\begin{proof}
Assign each \(p^e\parallel P\) to the last index \(i\) with
\(p\mid l_i\). Let \(b_i(v)\) be the product of the corresponding
character factors at \(n+uv\), with an empty product equal to one.
For \(0\le j\le t\) put
\begin{equation*}
 A_j=\frac{\displaystyle\sum_{v,k_1,\ldots,k_j}
 \Delta_{(l_1k_1,\ldots,l_jk_j)}
 \left(g_X\prod_{\nu>j}b_\nu\right)(v)}
 {V K_1\cdots K_j},
\end{equation*}
with the empty difference equal to the function itself.
Then \(|A_0|\) is the left side of the assertion by multiplicativity,
and \(A_t=T(X)\).

For \(i=j+1\), the difference of \(b_i\) in the numerator has
period \(l_i\). At each assigned prime, translation by \(l_i\)
preserves all unit conditions. On units the quotient is one by
Lemma~\ref{lem:common} with steps \(ul_1k_1,\ldots,ul_jk_j,ul_i\),
since \(p^e\mid l_1\cdots l_i\).
For fixed \(\vec{k}=(k_1,\ldots,k_j)\) write
\begin{equation*}
 B_{\vec{k}}(v)=\Delta_{(l_1k_1,\ldots,l_jk_j)}
 \left(g_X\prod_{\nu>i}b_\nu\right)(v).
\end{equation*}
On grouping \(v\) by its residue modulo \(l_i\), the periodic
factor is constant on each class and has modulus at most one.
Only \(|k_\nu|<K_\nu\) for \(1\le\nu\le j\) can contribute.
Expanding the square with \(v'=v+l_i k_i\) gives
\begin{equation*}
 \sum_{\vec{k}\in\Z^j}\sum_{a\bmod l_i}
 \left|\sum_{v\equiv a\bmod l_i} B_{\vec{k}}(v)\right|^2
 =V K_1\cdots K_i A_i .
\end{equation*}
Cauchy's inequality over the at most \(2^jK_1\cdots K_jl_i\)
choices of \(\vec{k},a\) now gives
\begin{equation*}
 |A_j|^2\le 2^j(l_iK_i/V) A_i\le 2^{j+1} A_i.
\end{equation*}
Iteration proves the lemma.
\end{proof}

To apply this inequality in the Burgess average we need a bound
for the number of pairs of congruent fractions modulo \(Q\).

\begin{lemma}\label{lem:pairs}
Let \(l,U\) be positive integers with \(U\le N\), and let \(\cA\subseteq[1,U]\cap\Z\) consist of
integers coprime to \(l\). For \(I=I(M,N)\) put
\begin{equation*}
 J_l(x)=\#\{(n,u)\in I\times\cA\mid n\equiv xu\pmod l\}.
\end{equation*}
Then
\begin{equation*}
 \sum_{x\bmod l}J_l(x)^2
 \ll NU\left(1+\frac{NU}{l}\right)\log(2U).
\end{equation*}
\end{lemma}

\begin{proof}
The left side counts solutions of \(nu'\equiv n'u\pmod l\)
with \(n,n'\in I\) and \(u,u'\in\cA\), since both denominators
are units. The remark of Friedlander and Iwaniec~\cite[p.~370]{FI}
with \(A=U\), \(H=N\) and modulus \(l\) bounds the number even
without the restriction to \(\cA\) by
\(O(U(1+NU/l)(N\log(2U)+U))\). Now use \(U\le N\).
\end{proof}

\subsection{The choice of the moment order}

\begin{proposition}\label{amplify}
With the notation of this section, suppose that \(U,V\) are
positive integers, \((\log q)^{-1/2}\le\eta\le 1/100\) and
\begin{align*}
 &Q\ge q^{2\eta},\qquad p\ge q^\eta\ (p\mid Q),\qquad
       \omega(Q)\le 100\log(2/\eta),\\
 &K\ge q^\eta,\qquad q^\eta\le U\le q,\qquad
 UV\le Nq^{-\eta},\qquad NU\ge Q^{1/2}q^\eta .
\end{align*}
Then \(|S_\chi(M,N)|\ll Nq^{-c_2\eta^2}\) for an absolute \(c_2>0\).
\end{proposition}

\begin{proof}
Take \(j=\lceil 2/\eta\rceil\), \(m=3j\). For every \(p\mid Q\)
we have \(K(p)\ge q^\eta\), so \(K(p)^{-j}\le q^{-2}\) and
\(K(p)^{-m}\le q^{-6}\). Since \(j\ll\sqrt{\log q}\),
\((Cm)^{Cm}=q^{o(1)}\) uniformly. Thus the second term inside
the braces in \eqref{bound} is \(O(1)\), and if \(p^3\mid Q\)
we have \(L\ll(\log q)^{O(1)}\).
In particular,
\begin{equation}\label{W}
 W=\sum_{X\bmod Q}'T(X)^m
 \ll 2^{mt}\sqrt Q\exp\big(O(\log^2(2/\eta))\big).
\end{equation}

Let \(\cA=\{1\le u\le U:(u,Q)=1\}\). For large \(q\),
\(|\cA|\ge U/2\), since \(\sum_{p\mid Q}1/p=o(1)\).
Translate the interval by \(uv\) and average over \(u\in\cA\),
\(1\le v\le V\). At most \(2UV\) end terms change. Applying
Lemma~\ref{remove} at each \(n,u\) gives
\begin{equation}\label{average}
 \frac{|S_\chi(M,N)|}{N}\ll
 \frac{UV}N+\frac1{NU}\sum_{X\bmod Q}J_Q(X)T(X)^{1/2^t}.
\end{equation}
Suppose \(p^3\mid Q\). For each \(u\in\cA\), the condition
\(X\bmod p\in E\) restricts \(n\) to \(|E|\) residue classes
modulo \(p\). Since \(N^2\ge V\sqrt Q\,q^{2\eta}\), we have
\(N\ge p^{3/4}q^\eta\). Hence \(T(X)\le1\) gives
\begin{equation*}
 \frac1{NU}\sum_{\substack{X\bmod Q\\X\bmod p\in E}}
 J_Q(X)T(X)^{1/2^t}
 \le |E|\left(\frac1p+\frac1N\right)
 \le L^2\left(p^{-1/2}+p^{-1/4}q^{-\eta}\right)
 \ll q^{-\eta/4},
\end{equation*}
where we used \(p\ge q^\eta\) and
\(\eta\log q\ge\sqrt{\log q}\).

For the remaining terms put \(b=m2^t\).
We write \(J_Q T^{1/2^t}=J_Q^{1-2/b}(J_Q^2)^{1/b}(T^m)^{1/b}\).
By H\"older's inequality and \(\sum_X J_Q(X)\le NU\),
followed by Lemma~\ref{lem:pairs},
\begin{align*}
 \frac1{NU}\sum_X' J_Q(X)T(X)^{1/2^t}
 &\le \left(\frac{\sum_X J_Q(X)^2}{(NU)^2} W\right)^{1/b}\\
 &\ll \left(\log(2U)\left(\frac1{NU}+\frac1Q\right)W\right)^{1/b}.
\end{align*}
The two fractions multiplied by \(\sqrt Q\) are each at most
\(q^{-\eta}\). The product of the exponential factor in
\eqref{W} and \(\log(2U)\) is at most \(q^{\eta/2}\) for
sufficiently large \(q\), since \(\eta\log q\ge\sqrt{\log q}\).
The \(b\)-th root of \(2^{mt}\)
is bounded. The last display is therefore \(O(q^{-\eta/(2b)})\).
Since \(b\ll1/\eta\), \eqref{average} proves the proposition.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{finish}

It suffices to consider \(0<\eps\le1/100\), since a decrease in
the absolute constant \(c\) then covers the rest of the range.
We may also assume \(\eps\sqrt{\log q}\ge 100\), as otherwise
the trivial bound suffices.

\subsection{Selecting the factors}

Suppose first that \(\chi\) is primitive. By Proposition~\ref{small}
we may assume that the full prime powers belonging to primes
greater than \(q^{1/4}\) have product greater than \(q^{9/20}\).
We choose \(P\) from the smaller primes so that it splits into
a bounded number of factors \(l_i\) small enough for differencing,
while \(Q=q/P\) has few prime factors.

List the primes \(p_i\le q^{1/4}\) dividing \(q\) in increasing
order. Write
\begin{equation*}
 p_i^{a_i}\parallel q,\qquad x_i=\log_q p_i,\qquad
 r_i=\sum_{\nu\le i}a_\nu x_\nu,\qquad r_0=0 .
\end{equation*}
Take the last index \(k\) for which \(2x_k\le r_k+\eps\), or
\(k=0\) if there is none. Put
\begin{equation*}
 P=\prod_{i\le k}p_i^{a_i},\qquad \rho=r_k,\qquad Q=q/P .
\end{equation*}
Then \(\rho<11/20\). For \(i>k\) we have \(2x_i>r_i+\eps\).
It follows that \(a_i=1\) and \(x_i>r_{i-1}+\eps\), whence
\begin{equation*}
 r_i+\eps>2(r_{i-1}+\eps).
\end{equation*}
There are at most \(\log(1+1/\eps)/\log 2\) such indices.
The primes greater than \(q^{1/4}\) occur at most three times
in all, counted with multiplicity. Thus \(Q\) is free of fourth
powers and contains at most one prime cube, which must be odd.
Also \(Q>q^{9/20}\) and every prime factor of \(Q\) exceeds
\(q^{\eps/2}\).

Put
\begin{equation*}
 z=\min\{1/4,(\rho+\eps)/2\}.
\end{equation*}
Every prime factor of \(P\) is at most \(q^z\) by the choice
of \(k\). Group these factors with multiplicity as in the proof
of Proposition~\ref{small}, with upper bound \(q^z\) for each group.
Six groups would have product greater than \(q^{3z}>P\).
Thus \(P=l_1\cdots l_t\) with \(t\le5\) and \(l_i\le q^z\).
When \(P=1\) take \(t=l_1=1\).

Choose
\begin{equation*}
 V=\lceil q^{z+\eps/4}\rceil,\qquad
 U=\lfloor q^{1/4+\eps/2-z}\rfloor .
\end{equation*}
Since \(z\le1/4\) and \(2z\le\rho+\eps\), we obtain
\begin{align*}
 K&\ge q^{\eps/4},\qquad
 \tfrac12 q^{\eps/2}\le U\le q,\qquad UV\le2Nq^{-\eps/4},\\
 NU&\ge\tfrac12 q^{1/2+3\eps/2-z}
 \ge\tfrac12\sqrt Q\,q^\eps .
\end{align*}
All the conditions of Proposition~\ref{amplify} hold with
\(\eta=\eps/8\). By the reductions at the start of this section,
the primitive estimate now holds throughout \(0<\eps\le1\).

\subsection{Induced characters}

Let \(\chi^*\) be the primitive character of conductor \(f>1\)
inducing \(\chi\). Put \(b=\prod_{p\mid q,\,p\nmid f}p\),
\(\alpha=\varphi(b)/b\) and \(D=q^{\eps/8}\).
If \(f\) is small, the interval may be much shorter than the
number of divisors of \(b\). We truncate inclusion and exclusion
before counting end terms.

Expand \(\prod_{p\mid b}(1-\one_{p\mid n})\) in decreasing order
of the primes. Stop each branch as soon as the product \(d\) of
the selected primes exceeds \(D\). The unexpanded product on that
branch is bounded by one. Each stopping product occurs once
and is either a prime or at most \(D^2\). Thus for \(|g|\le1\),
writing \(I=I(M,N)\) and \(\mu\) for the M\"obius function, we have
\begin{equation}\label{sieve}
 \frac1N\sum_{\substack{n\in I\\(n,b)=1}}g(n)
 =\frac1N\sum_{\substack{d\mid b\\d\le D}}\mu(d)
       \sum_{dv\in I}g(dv)
 +O\left(\sum_{\substack{d\mid b\\d>D}}\frac1d+
                 \frac{D^2+\omega(b)}N\right).
\end{equation}
The error is \(O(q^{-\eps/64})\). In fact,
\begin{equation*}
 \sum_{\substack{d\mid b\\d>D}}\frac1d
 \le D^{-1/4}\prod_{p\mid b}(1+p^{-3/4})
 \le q^{-\eps/32}\exp\big(O((\log q)^{1/4})\big),
\end{equation*}
by ordering the primes and using \(\omega(b)\ll\log q\).
Recall that \(\eps\log q\ge100\sqrt{\log q}\).
Taking \(g=1\) in \eqref{sieve} and replacing each inner count
by \(N/d+O(1)\) introduces a further error \(O(D/N)\).
The same bound for the tail of the divisor sum shows that the
proportion of the interval coprime to \(b\) is
\(\alpha+O(q^{-\eps/64})\).

Now take \(g=\chi^*\). If \(f<q^{\eps/2}\), complete periods
give a total contribution \(O(Df/N)=O(q^{-\eps/2})\) from
the main sum in \eqref{sieve}. Otherwise put
\(\delta=\eps\log q/(2\log f)\le1\). For each \(d\le D\) the
interval of \(v\) has length at least
\(f^{1/4}q^{7\eps/8}-1\ge f^{1/4+\delta}\).
Its length is at most \(2N/d\). Using
\(\chi^*(dv)=\chi^*(d)\chi^*(v)\), \(\delta^2\log f\ge\eps^2\log q/4\)
and \(\sum_{d\mid b}1/d\le\alpha^{-1}\), we obtain from the primitive
case, for an absolute \(c_3>0\),
\begin{equation*}
 \frac{|S_\chi(M,N)|}{N}
 \ll \min\{\alpha,\alpha^{-1}q^{-c_3\eps^2}\}+q^{-\eps/64}
 \ll q^{-c\eps^2}.
\end{equation*}
Here we used the support estimate for the first bound in the
minimum. This proves Theorem~\ref{main}.

\section*{Acknowledgments}

This work was supported by the National Natural Science Foundation
of China under Grant No.~12561001.

\section*{AI use declaration}

The author acknowledges the use of AI tools in preparing this manuscript and takes full responsibility for its content. 

\begingroup
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{0.42em plus 0.06em minus 0.04em}

\endgroup
\end{document}